\documentclass[11pt,reqno,oneside]{amsart}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.60in,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,microtype}
\usepackage[hidelinks,unicode]{hyperref}
\hypersetup{
  pdftitle={The real symmetric Grothendieck constant},
  pdfauthor={},
  pdfsubject={The sharp constant in the real unit-vector inequality of Friedland and Lim},
  pdfkeywords={Grothendieck inequality, correlation matrices, Gaussian rounding}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\Kg}{K_{\gamma}^{\R}}
\newcommand{\gval}[1]{\lVert #1\rVert_{\gamma}}
\newcommand{\sval}[1]{\lVert #1\rVert_{\theta}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\trans}{^{\mathsf T}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\conv}{conv}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\doiurl}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\allowdisplaybreaks[1]
\title{The real symmetric Grothendieck constant}
\author{}
\date{}

\begin{document}

\begin{abstract}
We prove that the real symmetric Grothendieck constant $K_\gamma^{\mathbb R}$
of Friedland and Lim is $\pi-1$. This is the sharp factor for replacing signs
by unit vectors in the absolute value of a real quadratic form with arbitrary
diagonal. The key step is to show that applying
$(\arcsin t-t)/(\pi/2-1)$ entrywise to any real correlation matrix gives the
correlation matrix of a random sign vector. We prove this by establishing
nonnegativity of the Taylor coefficients of
$\sin\bigl(\pi(\arcsin t-t)/(\pi-2)\bigr)$.
For the matching lower bound we discretize spherical measure and shift the
resulting positive semidefinite forms by a scalar multiple of the identity.
\end{abstract}

\maketitle

\section{Introduction}

How much can the absolute value of a quadratic form increase when each
sign is replaced by a unit vector and multiplication is replaced by the
inner product? For a real symmetric $n\times n$ matrix $A=(a_{ij})$, write
\begin{equation}\label{eq:objectives}
 \sval{A}=\max_{\varepsilon\in\{-1,1\}^n}|\varepsilon\trans A\varepsilon|,
 \qquad
 \gval{A}=\max_{u_1,\ldots,u_n\in S^{n-1}}
 \left|\sum_{i,j=1}^n a_{ij}\ip{u_i}{u_j}\right|.
\end{equation}
Here $S^{n-1}$ is the Euclidean unit sphere in $\R^n$. Allowing vectors in
an arbitrary real Hilbert space gives the same maximum, since their span
has dimension at most $n$.

Let $\Kg$ denote the least $K$ for which $\gval{A}\le K\sval{A}$ holds
in every dimension. Friedland and Lim \cite[Theorem~4.3, (55)--(57)]{FL}
proved $\Kg\le\sinh(\pi/2)$.\footnote{Corollary~4.6 of the arXiv version
\cite{FL} also states the bound $\sqrt{2}(8/\pi-1)$. This corollary is
absent from the \href{https://www.stat.uchicago.edu/~lekheng/work/sgi.pdf}{version
on Lim's webpage}. Our proof is independent of both estimates.}
We determine the sharp constant.

\begin{theorem}\label{thm:main}
For every real symmetric matrix $A$,
\[
                   \gval{A}\le(\pi-1)\sval{A}.
\]
For every $\eta>0$, some real symmetric matrix $A$ satisfies
$\sval{A}=1$ and $\gval{A}>\pi-1-\eta$.
Thus $\Kg=\pi-1$.
\end{theorem}

Both maxima in \eqref{eq:objectives} include the diagonal of $A$. In
particular, adding $bI_n/n$ translates each expression inside the absolute
value by $b$. We use this freedom in the lower bound. Replacing the spheres
and signs in \eqref{eq:objectives} by closed unit balls and scalars in
$[-1,1]$ gives the distinct problem defining $K_\Gamma^{\R}$
\cite[(56)]{FL}.

For a rectangular matrix $B$, take $A$ to have off-diagonal blocks $B$
and $B\trans$ and zero diagonal blocks. The objectives in
\eqref{eq:objectives} then equal twice the corresponding bilinear objectives
in Grothendieck's inequality \cite{G}. Thus $K_G^\R\le\Kg$
\cite[Proposition~4.4]{FL}. Another important case is $A\succeq0$.
Here the sharp factor is $\pi/2$ by the positive semidefinite Grothendieck
inequality of Rietz \cite[Theorem~4]{R} and Nesterov
\cite[Theorem~3.3]{N} and the sharpness argument of Alon and Naor
\cite[\S5.2]{AN}. See also \cite[Theorem~5.1]{FL}.

The positive semidefinite case suggests the value $\pi-1$. Normalize a
positive semidefinite form to have maximum one on signs. The affine map
$t\mapsto 2t-1$ sends its sign values into $[-1,1]$. Applied to a sequence
of such forms with vector maxima tending to $\pi/2$, it gives the lower
bound $\pi-1$. For the upper bound we express each Gram matrix of unit
vectors as
\[
                         X=\frac{\pi}{2}Y-
                         \left(\frac{\pi}{2}-1\right)Z,
\]
where $Y$ and $Z$ are both correlations of random signs. Gaussian
hyperplane rounding supplies $Y$. The main issue is to prove that the
remainder $Z$ can also be realized by signs.

\section{The lower bound}\label{sec:lower}

We first record the effect of the diagonal shift. If $B\succeq0$ and
$S=\sval{B}>0$, set
\begin{equation}\label{eq:shift}
                   A=\frac{2}{S}B-\frac{1}{n}I_n.
\end{equation}
Then $0\le\varepsilon\trans B\varepsilon\le S$ for every sign vector,
with equality on the right for some $\varepsilon$. Hence $\sval{A}=1$.
For any unit vectors $u_i$ we have
\begin{equation}\label{eq:test}
  \gval{A}\ \ge\ \sum_{i,j=1}^n a_{ij}\ip{u_i}{u_j}
     =\frac{2}{S}\sum_{i,j=1}^n b_{ij}\ip{u_i}{u_j}-1 .
\end{equation}
We give a finite weighted version of the spherical construction in
\cite[\S5.2]{AN} to obtain the required $B$ and $u_i$.

For $d\ge2$ let $\sigma_d$ be uniform probability measure on $S^{d-1}$ and put
\[
                   \mu_d=\int_{S^{d-1}} |x_1|\dd\sigma_d(x).
\]

\begin{lemma}\label{lem:sphere}
For every $d\ge2$ and $\delta>0$ there are unit vectors
$u_1,\ldots,u_n$ in $\R^d$ and a real positive semidefinite $n\times n$
matrix $B$ such that
\[
  0<\sval{B}\le(\mu_d+\delta)^2,\qquad
  \sum_{i,j=1}^n b_{ij}\ip{u_i}{u_j}\ge\frac1d .
\]
\end{lemma}

\begin{proof}
By compactness, choose a finite $\delta$-net $u_1,\ldots,u_n$ in the
sphere. Partition the sphere into Borel sets $E_i$ by assigning each point
to a nearest $u_i$, breaking ties by the least index. Put
$p_i=\sigma_d(E_i)$, and let $B$ be the Gram matrix of the vectors $p_i u_i$.
For every $v\in S^{d-1}$, rotation invariance and the triangle inequality give
\begin{align*}
 \sum_i p_i|\ip{v}{u_i}|
 &\le \sum_i\int_{E_i}\bigl(|\ip{v}{x}|+\|u_i-x\|\bigr)\dd\sigma_d(x)\\
 &\le \mu_d+\delta .
\end{align*}
As $B$ is positive semidefinite,
\[
 \sqrt{\sval{B}}
 =\max_{\varepsilon\in\{-1,1\}^n}\left\|\sum_i\varepsilon_i p_i u_i\right\|
 =\max_{v\in S^{d-1}}\sum_i p_i|\ip{v}{u_i}|.
\]
Indeed, express the norm as a maximum over $v$ and then maximize each
sign separately. The last quantity is positive since some $p_i>0$.

For the vector value, the matrix $M=\sum_i p_i u_i u_i\trans$ has trace
one. Applying Cauchy--Schwarz to its $d$ eigenvalues gives
\[
 \sum_{i,j} b_{ij}\ip{u_i}{u_j}
   =\sum_{i,j} p_i p_j\ip{u_i}{u_j}^2
   =\tr(M^2)\ge\frac{(\tr M)^2}{d}=\frac1d .\qedhere
\]
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:main}]
Apply \eqref{eq:shift} to the matrix $B$ in Lemma~\ref{lem:sphere}.
By \eqref{eq:test},
\[
               \sval{A}=1,\qquad
               \gval{A}\ge\frac{2}{d(\mu_d+\delta)^2}-1 .
\]
It remains to compute the limit of $d\mu_d^2$. Let $g$ be a standard
Gaussian vector in $\R^d$ and let $R=\|g\|$. By polar coordinates $g/R$
has law $\sigma_d$ and is independent of $R$. Thus
\[
                   \sqrt{2/\pi}=\E|g_1|=(\E R)\mu_d .
\]
Since $R^2$ is a sum of $d$ independent squares of standard normals, its
mean is $d$ and its variance is $2d$. Consequently
\[
 \E\left|\frac{R}{\sqrt d}-1\right|
 \le \E\left|\frac{R^2}{d}-1\right|
 \le\sqrt{\frac2d}.
\]
It follows that $d\mu_d^2\to2/\pi$. Taking $\delta=1/d$ now gives a
sequence of finite matrices for which the displayed lower bound tends to
$\pi-1$.
\end{proof}

\section{A decomposition into sign correlations}\label{sec:decomp}

Let $\cE_n$ be the set of real positive semidefinite $n\times n$ matrices
with diagonal entries one. These are precisely the Gram matrices of $n$
unit vectors. Write
\[
       \cC_n=\conv\{\varepsilon\varepsilon\trans:
                                      \varepsilon\in\{-1,1\}^n\}.
\]
Thus $Y\in\cC_n$ if and only if $Y=\E[\varepsilon\varepsilon\trans]$
for some random sign vector $\varepsilon$. For a scalar function $f$ on
$[-1,1]$, write $f[X]=(f(X_{ij}))_{i,j=1}^n$.

Define $F(t)=(2/\pi)\arcsin t$. Grothendieck's identity
\cite[Lemma~5.1]{AN} gives
\begin{equation}\label{eq:groth}
                        X\in\cE_n\quad\Longrightarrow\quad F[X]\in\cC_n .
\end{equation}
Indeed, write $X_{ij}=\ip{u_i}{u_j}$ and take
$\varepsilon_i=\sgn\ip{g}{u_i}$ with $g$ a common standard Gaussian vector.
For two noncollinear vectors making angle $\alpha$, the direction of the
projection of $g$ onto their plane is uniform. The signs differ on two arcs
of total length $2\alpha$ on the unit circle. Hence
$\E[\varepsilon_i\varepsilon_j]=1-2\alpha/\pi=F(\cos\alpha)$.
The same identity holds immediately at $\alpha=0,\pi$.

Friedland and Lim \cite[proof of Theorem~4.3]{FL} recover $X$ from $F[X]$
by expanding $F^{-1}(t)=\sin(\pi t/2)$, whose absolute coefficient sum is
$\sinh(\pi/2)$. We instead keep the linear term of $\arcsin t$ and group
all higher powers together. Put
\begin{equation}\label{eq:remainder}
    L=\frac\pi2-1,\qquad \phi(t)=\arcsin t-t,\qquad G(t)=\frac{\phi(t)}{L}.
\end{equation}
The power series of $\arcsin t$ shows that $G$ has nonnegative coefficients
summing to one. This already implies $G[X]\in\cE_n$ for $X\in\cE_n$.
We need the stronger conclusion $G[X]\in\cC_n$. To apply \eqref{eq:groth}
a second time, define
\begin{equation}\label{eq:Q}
     \lambda=\frac{\pi}{2L}=\frac{\pi}{\pi-2},\qquad
     Q(t)=F^{-1}(G(t))=\sin\bigl(\lambda\phi(t)\bigr).
\end{equation}
Since $|\phi(t)|\le L$ on $[-1,1]$, we have $F(Q(t))=G(t)$ throughout
this interval. The following lemma is the key point of the proof.

\begin{lemma}\label{lem:Q}
There are $q_j\ge0$ with $\sum_{j\ge0}q_j=1$ such that
\[
                  Q(t)=\sum_{j\ge0}q_j t^{2j+1}\qquad(-1\le t\le1).
\]
\end{lemma}

We prove Lemma~\ref{lem:Q} in Section~\ref{sec:positivity}. We first
explain how it yields the sharp bound.

\begin{proposition}\label{prop:decomp}
For every $X\in\cE_n$ we have $F[X],G[X]\in\cC_n$ and
\begin{equation}\label{eq:decomp}
                 X=\frac{\pi}{2}F[X]-\left(\frac{\pi}{2}-1\right)G[X].
\end{equation}
\end{proposition}

\begin{proof}
Write $X_{ij}=\ip{u_i}{u_j}$. For $k\ge1$, the entrywise power $X^{\circ k}$
is the Gram matrix of the unit vectors $u_i^{\otimes k}$, since their
inner products are $\ip{u_i}{u_j}^k$. By Lemma~\ref{lem:Q},
\[
               Q[X]=\sum_{j\ge0}q_j X^{\circ(2j+1)}
\]
is positive semidefinite by closedness of the positive semidefinite cone,
and each diagonal entry is $\sum_j q_j=1$. This argument is the sufficiency
direction of Schoenberg's theorem \cite{S}. Applying \eqref{eq:groth} to
$X$ and $Q[X]$ gives $F[X]\in\cC_n$ and $G[X]=F[Q[X]]\in\cC_n$.
Equation~\eqref{eq:decomp} follows entrywise from \eqref{eq:remainder}.
\end{proof}

\begin{proof}[Upper bound in Theorem~\ref{thm:main}]
For $Y=\E[\varepsilon\varepsilon\trans]\in\cC_n$, we have
$|\tr(AY)|=|\E[\varepsilon\trans A\varepsilon]|\le\sval{A}$.
Hence by \eqref{eq:decomp}, for each $X\in\cE_n$,
\[
    |\tr(AX)|\le\frac{\pi}{2}|\tr(AF[X])|+
                       \left(\frac{\pi}{2}-1\right)|\tr(AG[X])|
                 \le(\pi-1)\sval{A}.
\]
Since $\tr(AX)=\sum_{i,j}a_{ij}X_{ij}$, maximizing over $X$ gives the result.
\end{proof}

\subsection*{A convex hull formulation}
The least $K\ge0$ satisfying the following inclusion is $\pi-1$.
\begin{equation}\label{eq:inclusion}
             \cE_n\subseteq K\conv\bigl(\cC_n\cup(-\cC_n)\bigr)
                            \qquad\text{for all }n .
\end{equation}
Indeed, \eqref{eq:decomp} gives the inclusion with $K=\pi-1$, since the
sum of the two coefficient magnitudes is $\pi-1$. Conversely,
\eqref{eq:inclusion} implies $\gval{A}\le K\sval{A}$ by taking the trace
pairing with $A$, so $K\ge\pi-1$ by Theorem~\ref{thm:main}.

The rank-one members of $\cE_n$ are precisely the matrices
$\varepsilon\varepsilon\trans$ for sign vectors $\varepsilon$.
Thus the convex hull in \eqref{eq:inclusion} is their absolutely convex
hull. Oertel \cite[Theorem~3.2.6 and Remark~3.3.11]{O} asks whether one
can take $K=K_G^\R$ in this inclusion. The answer is negative, since
Krivine's bound \cite{K} gives $K_G^{\R}\le\pi/(2\log(1+\sqrt2))<\pi-1$.

\section{Nonnegative coefficients of the transformed kernel}\label{sec:positivity}

We now prove Lemma~\ref{lem:Q}. The alternating signs in the sine series
make direct expansion of $Q$ inconvenient. Instead, we construct a positive
integral operator that fixes $Q$ and preserves nonnegative power series
coefficients. Averaging its iterates will produce a nonzero fixed point
with the required coefficients. An elementary differential equation then
identifies that fixed point up to a scalar.

Retain $L,\phi,\lambda$ from \eqref{eq:remainder}--\eqref{eq:Q} and set
\[
   \psi(x)=\lambda\phi(x),\qquad
   w(x)=\phi'(x)=\frac{1}{\sqrt{1-x^2}}-1\quad(0\le x<1).
\]
The function $\psi$ is a strictly increasing homeomorphism from $[0,1]$
onto $[0,\pi/2]$. The weight $w$ is nonnegative and integrable, with
integral $L$. For a bounded measurable $f$ on $[0,1]$, put
\begin{equation}\label{eq:T}
   (Tf)(x)=\lambda^2\int_0^x w(u)\int_u^1 w(v) f(v)\dd v\dd u .
\end{equation}
This defines a continuous function on $[0,1]$ and preserves pointwise
order. Writing $f(x)=g(\psi(x))$ and changing variables in both
integrals gives
\begin{equation}\label{eq:S}
   (Tf)(x)=(Sg)(\psi(x)),\qquad
   (Sg)(t)=\int_0^t\int_s^{\pi/2}g(r)\dd r\dd s .
\end{equation}
In particular $S(\sin)(t)=\int_0^t\cos s\dd s=\sin t$, so $TQ=Q$.

\begin{lemma}\label{lem:preserve}
Suppose $f(x)=\sum_{m\ge0}c_m x^{2m+1}$ on $[0,1]$, where $c_m\ge0$
and $\sum_m c_m<\infty$. Then $Tf$ has a series of the same form, with
nonnegative summable coefficients.
\end{lemma}

\begin{proof}
First take $f(v)=v^{2m+1}$, with $m\ge0$. For $0\le u<1$ we have
\begin{equation}\label{eq:factor}
  (Tf)'(u)=\lambda^2\bigl(1-\sqrt{1-u^2}\bigr)D_m(u),\qquad
  D_m(u)=\frac{\displaystyle\int_u^1 w(v)v^{2m+1}\dd v}{\sqrt{1-u^2}} .
\end{equation}
The factor $1-\sqrt{1-u^2}$ has an even series with nonnegative coefficients
by integration of $u/\sqrt{1-u^2}$ from zero. To treat $D_m$, write
\[
       (1-u^2)^{-1/2}=\sum_{j\ge0}a_j u^{2j},\qquad
       a_j=4^{-j}\binom{2j}{j}.
\]
We use two expressions for $D_m$, each of which controls one range of
coefficients.

For $0\le j\le m$, the coefficient of $u^{2j}$ in $D_m$ is
\[
                      a_j\int_0^1 w(v)v^{2m+1}\dd v>0 .
\]
Indeed, $w(v)=O(v^2)$ at zero, so the subtracted integral
$\int_0^u w(v)v^{2m+1}\dd v$ starts in degree $2m+4$.

For $j>m$, split $w(v)$ into its two terms. In the term containing
$(1-v^2)^{-1/2}$, set $y=\sqrt{(1-v^2)/(1-u^2)}$. Since
$v\dd v=-y(1-u^2)\dd y$, this yields
\begin{equation}\label{eq:D}
   D_m(u)=\int_0^1(1-y^2+y^2u^2)^m\dd y
                  -\frac{1-u^{2m+2}}{(2m+2)\sqrt{1-u^2}} .
\end{equation}
The integral is a polynomial of degree $m$ in $u^2$. Thus the coefficient
of $u^{2j}$ for $j>m$ is
\[
               \frac{a_{j-m-1}-a_j}{2m+2}\ge0,
         \qquad\text{since}\quad \frac{a_{j+1}}{a_j}=\frac{2j+1}{2j+2}.
\]
Formula~\eqref{eq:D} also shows that the series converges for $|u|<1$.
It follows from \eqref{eq:factor} and $(Tf)(0)=0$ that $Tf$ has an odd
power series with nonnegative coefficients on $[0,1)$. Continuity at one
and monotone convergence give summability and equality there as well.

For general $f$, apply the monomial case to the partial sums and use
monotone convergence in \eqref{eq:T}. All resulting series have
nonnegative terms on $[0,1]$, so we may collect like powers. Their
coefficient sum is $(Tf)(1)\le\lambda^2 L^2\|f\|_\infty<\infty$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:Q}]
Integrating the series for $\lambda w$ gives an odd series for $\psi$ with
nonnegative coefficients summing to $\psi(1)=\pi/2$. For $0\le t\le\pi/2$,
the chord and tangent bounds on $\sin t$ give
$\sin t\le t\le(\pi/2)\sin t$. Therefore $Q\le\psi\le(\pi/2)Q$ on
$[0,1]$. Since $T$ preserves order and fixes $Q$, we have
\begin{equation}\label{eq:squeeze}
                 Q\le T^j\psi\le(\pi/2)Q\qquad(j\ge0).
\end{equation}
Consider the averages
\[
   f_N=\frac1N\sum_{j=0}^{N-1}T^j\psi,\qquad
   Tf_N-f_N=\frac{T^N\psi-\psi}{N}.
\]
By \eqref{eq:squeeze} we have $\|Tf_N-f_N\|_\infty\le\pi/(2N)$.
Applying Lemma~\ref{lem:preserve} to each iterate yields
\[
 f_N(x)=\sum_{m\ge0}c_{N,m}x^{2m+1},\qquad c_{N,m}\ge0,\qquad
 \sum_m c_{N,m}=f_N(1)\le\pi/2 .
\]

Take a diagonal subsequence along which $c_{N,m}\to c_m$ for every $m$.
Then $c_m\ge0$ and $\sum_m c_m\le\pi/2$ by the bounds on finite partial
sums. Set $f(x)=\sum_{m\ge0}c_m x^{2m+1}$, which is continuous on $[0,1]$.
For $0\le x<1$, the terms with $m\ge M$ in the series for $f_N$ sum to
at most $(\pi/2)x^{2M+1}$. Thus $f_N(x)\to f(x)$ along this subsequence
for every $x<1$. In particular $f\ge Q$ on $[0,1)$.

The uniform bound in \eqref{eq:squeeze} and integrability of $w$ allow
dominated convergence in \eqref{eq:T}, since the endpoint $v=1$ has
measure zero. Hence $Tf_N\to Tf$ pointwise, and the vanishing difference
$Tf_N-f_N$ yields $Tf=f$ on $[0,1)$ and then at $1$ by continuity.

Now put $g=f\circ\psi^{-1}$. By \eqref{eq:S} we have $g=Sg$, so
$g(0)=0$ and $g'(t)=\int_t^{\pi/2}g(r)\dd r$. Differentiating once
more gives $g''=-g$. Thus $g(t)=b\sin t$ for a constant $b$, and $b>0$
because $f\ge Q$ on $[0,1)$. We conclude that $Q=f/b$ on $[0,1]$.
Its coefficients are nonnegative and sum to $Q(1)=1$. Oddness extends
the representation to $[-1,1]$.
\end{proof}

\section*{Methodology}
OpenAI Codex (GPT-6) was used to develop the proofs, search the literature,
check the arguments, and draft the manuscript.

\end{document}